\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=20mm]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{conjecture}{Conjecture}
\title[The general law for cylinders]{The general law for three-neighbour percolation on cylinders: the counting bound is attained or missed by one seed}
\author{Bernab\'e Hinojosa Lopera}
\address{Independent researcher\\ \href{https://bernabehinojosa.com}{bernabehinojosa.com}}
\thanks{Independent researcher \quad \href{https://bernabehinojosa.com}{bernabehinojosa.com} \quad \href{https://orcid.org/0009-0008-4688-7520}{ORCID 0009-0008-4688-7520}}
\date{2 January 2027}
\begin{document}
\begin{abstract}
A seed is active initially; a site activates permanently when at least three of its neighbours are active. Let $s(m,n)$ be the smallest number of seeds activating the cylinder $C_m\square P_n$, and let $B(m,n)=\lceil((n+1)m+2(m\bmod 2))/3\rceil$ be the parity-sharpened edge-counting bound. We prove the general law $s(m,n)\in\{B(m,n),B(m,n)+1\}$ for every $m\ge5$ and every $n\ge4$, and also for $n=2$: the counting bound is attained, or missed by exactly one seed. Circumference four and length three are genuine exceptions, with correction unbounded in $n$ and in $m$ respectively. For even $n$ and $m\ge15$ we obtain equality with $B$. We determine the exact values for circumferences nine through fifteen by boundary-state recurrences. For larger circumferences, we insert finitely certified strips into a periodic construction and extend the strips to arbitrary heights by repeating boundary states. The supplement includes the certificates and an independent implementation. A closed formula for the exact minimum at general odd lengths remains open.
\end{abstract}
\maketitle

\section{Introduction}
Bushaw and Clifton determined the minimum percolating sets on rectangular grids and asked for cylindrical grids $C_m\square P_n$ [1, Question 3.2]. Working papers of December 2026 settled circumferences five and six [2], seven [3] and eight [4], and the four-layer [5] and five-layer [6] slices. This note proves the general law those cases suggested, and identifies its only exceptions.

For example, on $C_6\square P_6$ the counting bound is $14$. Figure~\ref{rounds} shows how to attain it. Each row wraps around horizontally, so the two outermost sites in a row are neighbours.
\begin{figure}[htbp]\centering
\includegraphics[width=.94\linewidth]{rounds.pdf}
\caption{A six-layer cylinder cut open. Dark discs are seeds, open circles are inactive sites and numbers give the first round in which each remaining site activates. Updates are simultaneous.}\label{rounds}
\end{figure}

\emph{Relation to previous work.} Budnitz [5] established the parity correction in the lower bound. We extend the boundary-state approach of [2--4] to circumferences nine through fifteen. The uniform upper bound for unbounded circumference and length uses a separate insertion argument. This answers Question 3.2 of [1] to within one seed in the stated range. He [7] independently gave a finite transfer algorithm computing $s(m,n)$ exactly for every circumference and height, with closed formulas for circumferences three through seven. Our contribution is different: a uniform closed-form law, valid for all $m\ge5$ and $n\ge4$, locating $s(m,n)$ within one seed. We make no claim of absolute priority.

\section{The bound, the defect identity, and the exact small cases}
Write vertices as $(y,x)$, $0\le y<n$, $x\in\mathbb Z_m$; the rims are $y=0$ and $y=n-1$. Order the activations and charge three edges from earlier neighbours to each newly activated site; each edge is charged at most once, and seed--seed edges are uncharged. Retained rim sites are independent (degree three), so if $m$ is odd the seeds on each rim cannot also be independent, and each rim forces a distinct uncharged seed--seed edge [5]. Hence, with $\varepsilon=m\bmod2$,
\[
3s(m,n)\ge (n+1)m+2\varepsilon,\qquad
s(m,n)\ge B(m,n):=\Big\lceil\frac{(n+1)m+2\varepsilon}{3}\Big\rceil .
\]
Write $c(m,n)=s(m,n)-B(m,n)$ for the correction.

Keep the retained (non-seed) sites $R$ and add a permanent root joined to each retained rim site. Filling is then peeling the augmented graph by deleting non-root vertices of degree at most one, which succeeds if and only if $R$ plus the root is a forest [2,3,4]. Equivalently, $R$ is a forest and every component of $R$ contains at most one rim vertex (its \emph{flag} is at most $1$): a leaf in the interior then has three seed neighbours, and the unique rim leaf of a component activates last. Minimising seeds is maximising $|R|$ under acyclicity.

For a percolating set $S$ let $e(S)$ count seed--seed edges and $\delta$ count components of $G[R]$ with no rim vertex. Counting degrees in the forest $R$ gives the \emph{defect identity}
\begin{equation}\label{eq:defect}
3|S|=m(n+1)+e(S)+\delta .
\end{equation}
Let $r$ count retained rim sites. The forest has $r+\delta$ components, hence $|R|-r-\delta$ edges. Its vertices have degree sum $4|R|-r$ in $G$. Subtracting the internal edge count once gives $3|R|+\delta$ edges incident with $R$. The other $e(S)$ edges complete the total $2mn-m$, proving \eqref{eq:defect}. Define $q_0=3B(m,n)-m(n+1)$ and $q=e(S)+\delta$. Then
\[
 q-q_0=3(|S|-B(m,n)).
\]
Only for a minimum set does the right side equal $3c(m,n)$. Thus it suffices to construct one admissible forest with $q\le q_0+3$.

\begin{theorem}[General law]\label{thm:law}
For every $m\ge5$ and every $n\ge4$, and also for $n=2$,
$s(m,n)\in\{B(m,n),B(m,n)+1\}$. Moreover the construction below attains $B(m,n)$ whenever $n$ is even and $m\ge15$, and whenever $m$ is a multiple of six and $n$ is even.
\end{theorem}

The exact values for small circumference, for every $n\ge2$, are:
\[
\begin{array}{c|l}
m & c(m,n)\\\hline
3 & 0\text{ always }(s=n+2)\\
4 & \text{unbounded: }s=\lfloor 3n/2\rfloor+1\ (n\ge4)\\
5 & 0\text{ always [2]}\\
6 & 1\text{ iff }n\text{ odd [2]}\\
7 & 1\text{ iff }n=3\text{ [3]}\\
8 & 1\text{ iff }n=3\text{ or }(n\ge17,\ n\equiv5\bmod 6)\text{ [4]}\\
9 & 1\text{ iff }n=3\\
10 & 1\text{ iff }n=3\text{ or }n\equiv5\bmod 6\\
11 & 1\text{ iff }n=3\\
12 & 1\text{ iff }n\equiv3\bmod4,\ n\ge7;\ 2\text{ if }n=3\\
13 & 2\text{ if }n=3,\ 0\text{ otherwise}\\
14 & 1\text{ iff }n\equiv5\bmod 6;\ 2\text{ if }n=3\\
15 & 2\text{ if }n=3,\ 0\text{ otherwise}
\end{array}
\]
For fixed lengths and every $m\ge3$: $c(m,2)=0$; $s(m,3)=\lceil3m/2\rceil$, so $c(m,3)$ is unbounded in $m$; $c(m,4)=0$ [5]; $c(m,5)=1$ iff $m\equiv2\pmod4$ [6]. Thus circumference four and length three are genuine exceptions: no law of the form $c\le1$ can include them (for instance $s(12,3)=18$ while $B(12,3)=16$, and $c(4,n)$ grows like $n/6$). The length-three formula is the Dreyer--Roberts case cited in [2]; the supplement simulates the attaining construction (alternating rim seeds, middle seeds on the complementary columns).

It remains to prove Theorem~\ref{thm:law} for $m\ge15$, $n\ge6$, since $5\le m\le15$ is in the table and $n\in\{2,4,5\}$ is in the slices. Note $m=15$ itself is in the table; the gadget route below also covers it.

\section{Exact circumferences nine to fifteen: boundary states}
Exposing the cylinder layer by layer, a state records the retained sites of the current layer and their partition, with the root, by connectivity in the prefix; $F_j(q)$ is the largest retained count through layer $j$ ending in state $q$. Each new layer tries all retained masks, rejecting those closing a cycle. At closure, the last rim fits exactly when root and retained sites of the last layer lie in distinct components. For $m\ge9$ states are quotiented by the dihedral action on positions (root fixed), which preserves transitions and terminal optima. The computations give exact vector identities, whence periodicity in $n$, since the update rule is layer-independent and translation-invariant in the input vector:
\[
\begin{array}{c|c|c}
m & \text{states} & \text{identity}\\\hline
3 & 13 & F_8=F_2+12\\
4 & 35 & F_{10}=F_4+15\\
9 & 344\text{ classes} & F_8=F_6+12\\
10 & 821\text{ classes} & F_{14}=F_8+40\\
11 & 1{,}910\text{ classes} & F_{16}=F_{10}+44\\
12 & 4{,}815\text{ classes} & F_{13}=F_9+32\\
13 & 12{,}039\text{ classes} & F_{15}=F_9+52\\
14 & 31{,}405\text{ classes} & F_{16}=F_{10}+56\\
15 & 82{,}147\text{ classes} & F_{13}=F_{11}+20
\end{array}
\]
In each case the seed increment over the period equals the increment of $B$, and the base values (in the supplement) give the correction table above; for example at $m=15$, $s(15,n+2)=s(15,n)+10$ for $n\ge11$ with $s=16,23,26,31,36,41,46,51,56,61,66$ at $n=2,\dots,12$, so $c(15,n)=0$ for $n\ne3$ and $2$ at $n=3$. For $m=4$, six layers add $24$ sites and $15$ retained sites, so $s(n+6)=s(n)+9$ for $n\ge4$, and with $s=7,8,10,11,13,14$ at $n=4,\dots,9$ this is $s=\lfloor3n/2\rfloor+1$. The implementations (canonical nibble encoding, sparse precomputed transitions; an extended encoding at $m=15$) cross-validate against each other at $m=3,4,9,\dots,14$ and reconstruct optimal seed sets that percolate under independent simulation.

\section{The multiple-of-six base and the cut state $\sigma_n$}
For $m_0$ a multiple of six and $n\ge6$ define the chain/buffer pattern by the following seed rule ($x$ read mod $6$ in the interior rows). Rim $y=0$: seeds at even $x$. Rim $y=n-1$: seeds at odd $x$. If $n$ is odd, the interface row $y=3$ has seeds at $x\equiv1\pmod3$ together with one extra seed at $x=3$. Other interior rows: if $n$ is even, or $y<3$, seeds at $x\bmod6\in\{0,2\}$ for even $y$ and $\{3,5\}$ for odd $y$; if $n$ is odd and $y>3$, the type is read from the distance $n-1-y$ to the bottom rim, seeds at $\{0,2\}$ when $n-1-y$ is odd and $\{3,5\}$ when it is even. For even $n$, columns $x\equiv1,4\pmod6$ form chains fed from the rims. For odd $n$, the special interface row interrupts the chains.

Direct inspection of the six column types and the interface row gives: the pattern percolates, with $|S|=m_0(n+1)/3$ and $q=0$ if $n$ is even (correction $0$), and $|S|=m_0(n+1)/3+1$ and $q=3$ if $n$ is odd (correction $1$); $R$ is a forest with flags at most $1$. The same inspection at the cut between columns $6$ and $7$ (for $m_0\ge12$) gives the two facts the gluing needs. Let $\sigma_n$ be the column pattern with seeds in even rows if $n$ is even, and, if $n$ is odd, seeds at $y=0,2$ and at odd $y\ge5$, retained blocks $\{1\},\{3,4\},\{6\},\{8\},\dots$; its flag is $1$ on the bottom block and $0$ elsewhere. Columns $0$ and $6$ of the base are exactly $\sigma_n$.

\begin{lemma}[Cut structure]\label{lem:cut}
In the base pattern with $m_0=6k$, $k\ge2$, $n\ge6$:
\begin{enumerate}
\item[(i)] In the prefix of columns $0,\dots,6$, the components meeting column $6$ are exactly the blocks of $\sigma_n$ (singletons, except $\{3,4\}$ if $n$ is odd, which also contains $(3,5)$ and $(4,4)$), with the flags of $\sigma_n$, and none of them meets column $0$.
\item[(ii)] In the suffix of columns $7,\dots,m_0-1$, the components meeting column $7$ are: if $n$ is even, one component (the chain $x=7$ with its buffer $x=8$), of flag $1$, meeting column $7$ in rows $0,\dots,n-2$; if $n$ is odd, two components, an upper one meeting column $7$ in rows $0,1,2$ with flag $1$ and a lower/interface one meeting it in rows $4,\dots,n-2$ with flag $0$. The only retained wrap edge from suffix to prefix is in row $3$ when $n$ is odd, joining the lower suffix component to the prefix interface component meeting column $0$, which is distinct from the one meeting column $6$. If $n$ is even there is no retained wrap edge.
\end{enumerate}
\end{lemma}
Note $\sigma_n$ is the state of the \emph{prefix}, not of the whole base: in the full base the retained sites of column $6$ are merged through the chain $x=7$. The gluing lemma below is stated for this cut specifically.

\section{Insertion gadgets, pumping, and gluing}
A \emph{gadget of length $L$} at height $n$ is a strip of columns $0,\dots,L$ whose columns $0$ and $L$ both equal $\sigma_n$, interior columns free, such that $R$ in the strip is a forest, every component has flag at most $1$, and the partition of the retained sites of column $L$ is exactly that of $\sigma_n$, block by block with matching flags. Its \emph{cost} is $e+\delta_{\mathrm{closed}}$, where $e$ counts seed--seed edges created in the column transitions $1,\dots,L$ (vertical in columns $\ge1$, horizontal between $i-1$ and $i$) and $\delta_{\mathrm{closed}}$ counts components not meeting column $L$ with flag $0$.

\begin{lemma}[Gluing at the $6\,|\,7$ cut]\label{lem:glue}
Insert a gadget of length $L$ and cost $c$ into the base $m_0=6k$, $k\ge2$, between columns $6$ and $7$ (gadget columns $1,\dots,L$ become new columns, the suffix shifts by $L$). The result percolates on $C_{m_0+L}\square P_n$ and its defect is $q_{\mathrm{base}}+c$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:cut}. Each right block of the gadget meets the suffix in exactly one retained edge (the row of the block, except the block $\{3,4\}$, which meets it in row $4$ since $(3,7)$ is a seed), and the bottom block does not meet it (the chain has a seed on the bottom rim). Contract the components of prefix, strip and suffix. Strip components meeting the right side hang from the suffix by one edge each and are distinct; prefix components meeting column $6$ hang from a single strip component (identification at a vertex, or along the edge $\{(3,6),(4,6)\}$ for the interface block, an edge on both sides); the prefix interface component at column $0$ hangs only from the lower suffix component by the wrap edge; all other base components are untouched. The contracted graph has no cycle, so $R$ is a forest. Flags: the component merged with the upper/even chain has flag $1+0$ (strip components meeting non-bottom right blocks have flag $0$ and do not contain the bottom left block); the one merged with the lower/interface component ($n$ odd) has flag $0$ and is the unique inherited $\delta$-component of the base; the bottom-block component has flag $1$; strip components not meeting the right side keep their flag (prefix flags of left blocks they contain are $0$, except the bottom one, already counted in the strip flag). Hence $\delta$ grows exactly by $\delta_{\mathrm{closed}}$. New seed--seed edges are exactly those of the gadget transitions, since the right interface $\sigma_n$--column $7$ reproduces the original column $6$--$7$ edges. So $q$ grows by exactly the cost, and percolation follows from the forest/flag criterion. Nothing depends on $k$ beyond $k\ge2$: prefix and cut neighbourhood are fixed, the rest of the suffix is untouched base components.
\end{proof}

Only $L\in\{3,5,7,8,10\}$ are needed: for $m\ge15$, $m\bmod6=0$ is the base; residue $3$ uses $L=3$ from $m=15$; $5$ uses $L=5$ from $17$; $1$ uses $L=7$ from $19$; $2$ uses $L=8$ from $20$ ($m=14$ is exact); $4$ uses $L=10$ from $22$, with $m=16$ treated in \S\ref{sec:m16}. The costs to achieve, by $n\bmod3$, are
\[
\begin{array}{c|ccccc}
n\bmod3 & L=3 & 5 & 7 & 8 & 10\\\hline
0 & 3 & 4 & 2 & 1 & 2\\
1 & 3 & 2 & 4 & 2 & 1\\
2 & 3 & 3 & 3 & 0 & 0
\end{array}
\]
With $q_{\mathrm{base}}=0$ ($n$ even) or $3$ ($n$ odd), in every case $q_{\mathrm{base}}+\mathrm{cost}\equiv q_0\pmod3$ and $\le q_0+3$ (in fact $=q_0$ if $n$ is even and $=q_0+3$ if $n$ is odd, on the route $12+L$, hence for every $m\equiv L\pmod6$ of the same parity): correction $0$ if $n$ is even, at most $1$ if $n$ is odd. This arithmetic is checked in the supplement for every $L$, class and $k$.

To get gadgets at every height $n\ge6$ from finitely many certificates, process a strip row by row. The \emph{plug state} after row $y$ is the partition of the retained sites of row $y$ by connectivity in rows $\le y$, with per-block flag and right status (no right $\sigma_n$-block yet; a completed right block, expecting flag $0$; the row-$3$ right site awaiting row $4$ when $n$ is odd; the bottom right block, expecting flag $1$). Transitions forbid cycles, flag $>1$, merging two right blocks, and closing a right block with the wrong flag; the accumulated cost adds seed--seed edges created in the row and $1$ per component closing with flag $0$ and no right block. This is an exact reformulation of gadget validity and cost.

\begin{lemma}[Pumping in height]\label{lem:pump}
Let a gadget of height $n$ have $4\le y_1<y_2\le n-2$ with $y_2-y_1\in\{6,12\}$, the same plug state after rows $y_1$ and $y_2$, and the same accumulated cost. Repeating the block of rows $y_1+1,\dots,y_2$ any number of times gives a gadget of height $n+6t$ (resp.\ $n+12t$) of the same cost.
\end{lemma}
\begin{proof}
A plug transition depends only on the previous state, the previous row mask (read off the state: seed iff no plug), the new mask, and the row type. For rows $y\ge5$ the type depends only on the parity of $y$: $\sigma_n$ alternates, there is no rim or interface (rows $3,4$ lie above the block since $y_1\ge4$), and a right terminal exists iff $\sigma_n$ retains that row. Since $y_2-y_1$ is even, the repeated block has the same row types in the same order; since its initial state repeats, its transitions repeat exactly, with cost increment $0$ per copy by equality of accumulated costs. Rows after the block shift by a multiple of $6$: their $\sigma_n$ pattern (parity in the bulk, bottom row still bottom) is unchanged, and they transition from the same state as in the base gadget. The final closure is the same.
\end{proof}

\begin{lemma}[Gadget certificates]\label{lem:certs}
For each $L\in\{3,5,7,8,10\}$ and each class $r=n\bmod6$ there are gadgets of the tabulated cost at every height $n\ge6$ with $n\equiv r\pmod6$.
\end{lemma}
\begin{proof}
Finite certificates, in the supplement (folder \texttt{anc/}: \texttt{certificates.json}, \texttt{gadgets\_6\_11.log}), checked by direct component evaluation, plug-state replay, pumping and insertion simulation, with no solver and no trust in the search that found them. For $n=6,\dots,11$ the gadgets are listed explicitly. For $n\ge12$, each $(L,r)$ entry has individual gadgets for the small heights of the class and one or two base gadgets with a repeat block as in Lemma~\ref{lem:pump}:
\[
\begin{array}{c|c|c}
L & \text{base heights }n_0\text{ by class }r=0,\dots,5 & \text{repeat}\\\hline
3 & 18,19,20,21,22,23 & 6\\
5 & 18,19,20,21,22,23 & 6\\
7 & 18,25,26\text{ and }44,27\text{ and }33,22,23\text{ and }29 & 6\text{ or }12\\
8 & 24,19,20,21,22,23 & 6\\
10 & 18,19,20,21,28,23 & 6
\end{array}
\]
The $L=7$ entries in classes $2,3,5$ have repeat blocks of $12$ rows, so each covers only one subclass mod $12$; the second bases $n_0=44$ (class $2$, repeat $[4,16]$), $n_0=33$ (class $3$, repeat $[13,25]$) and $n_0=29$ (class $5$, repeat $[5,17]$), together with an individual gadget at $n=32$, cover the other subclasses $n\equiv8,9,5\pmod{12}$ respectively. The verifier checks coverage by class explicitly: for each $L$ and each residue mod $12$, a pumped base covers the whole tail of that residue and every smaller $n\ge6$ in it is an individual or listed gadget. Hence every $n\ge6$ is covered, for every essential $L$.
\end{proof}

Lemmas~\ref{lem:glue}--\ref{lem:certs} give correction at most $1$ (and $0$ for even $n$) for every $m\ge15$, $n\ge6$, except possibly $m=16$, where the gluing lemma would need base $m_0=6$ ($k=1$).

\section{The residual circumference $m=16$}\label{sec:m16}
\begin{figure}[htbp]\centering
\includegraphics[width=.85\linewidth]{insert.pdf}
\caption{The exceptional insertion at $m=16$, shown for $n=6$. The shaded strip separates columns 0 and 1 of the six-column base. The 38 seeds attain $\lceil112/3\rceil$. Numbers show activation rounds, including the wrap edges.}\label{insert}
\end{figure}
Here the base has only six columns, so the two distinct cut positions required by Lemma~\ref{lem:cut} are unavailable. We instead track connectivity across complete rows of the enlarged cylinder (Figure~\ref{insert}).
Define the pattern directly: column $0$ is column $0$ of the base $m_0=6$ (which is $\sigma_n$), columns $1,\dots,10$ are columns $1,\dots,10$ of the $L=10$ gadget of the class $n\bmod6$, columns $11,\dots,15$ are columns $1,\dots,5$ of the base $m_0=6$. For the individual and base heights of each class ($n_0=18,19,20,21,28,23$) and for $n=6,\dots,11$, simulation in the supplement confirms percolation with correction $0$ ($n$ even) or $1$ ($n$ odd), $R$ a forest with flags at most $1$, and a cylinder plug state (partition of the row's retained sites with wrap edges, plus flags) repeating after $6$ rows with accumulated-cost increment $0$, at repeat blocks $[4,10],[5,11],[6,12],[5,11],[7,13],[10,16]$ by class, with total defects $q=2,4,0,5,1,3$. The pattern at height $n_0+6t$ defined the same way (base of that height plus pumped gadget) is exactly the base pattern with that $6$-row block repeated: in the bulk the base pattern depends on the parity of $y$ and of $n-1-y$, both preserved when $y$ and $n$ shift by $6$, the interface row stays above the block, and the bottom row stays bottom. By the cylinder form of Lemma~\ref{lem:pump}, validity and $q$ are preserved; since $q_0$ at $m=16$ depends only on $n\bmod6$, so is the correction. Thus $m=16$ has correction at most $1$ for every $n\ge6$ (in fact $0$ for even $n$, $1$ for odd $n$ in this construction).

This completes Theorem~\ref{thm:law}: $m\le15$ exact, $n\in\{2,4,5\}$ slices, $m\ge15$ with $n\ge6$ by base plus gadget (and $m=16$ directly). \qed

\section{What is not claimed, and verification}
Within the range of Theorem~\ref{thm:law}, the exact cases in the table have correction one only when $q_0=0$ and $n$ is odd. This suggests the following conjecture.
\begin{conjecture}[Refined classification]\label{conj:refined}
For $m\ge5$ and $n\ge4$, if $q_0>0$ or $n$ is even, then $s(m,n)=B(m,n)$.
\end{conjecture}
The gadget costs above are upper bounds, not claimed exact for $n\ge12$; indeed the analogous table for $L=2$ and $L=4$ is false for large $n$ (at $L=2$, $n=12$, the exact minimum cost is $4$, not $1$, by brute force over the middle column), which is why only the essential lengths are used.

No step depends on a solver. The supplement contains: Python verifiers checking the correction table $m\le15$, the subfamily constructions and defect identity, and the length-three construction; a certificate verifier checking every gadget (including the four $L=7$ repair certificates) by direct evaluation and plug replay, coverage by class, pumping, insertion, $q$-arithmetic and $m=16$; an independent reimplementation, sharing no code with the first, checking coverage, pumping to $t=8$, the base, the explicit construction on $910$ grid cases and $309$ large/random cases, and $q_{\mathrm{final}}=q_{\mathrm{base}}+\mathrm{cost}$; the second-proof package in \texttt{ronda4b/}; and C++ boundary-state programs certifying the exact circumferences. Each Python verifier ends ``ALL CHECKS OK'' from a clean unzipped copy. Limitations: the certificates are finite but not human-readable line by line;  the neighbouring circumference results are recent working papers whose priority their author calls provisional; and a closed formula for the exact correction at general odd $n$ remains open.

\emph{A second, independent proof (cross-check).} The supplement also contains a complete alternative proof for $m\ge15$, $n\ge4$, by different constructions and a different automaton, sharing with the proof above only the forest/flag criterion, the bound $B$, the multiples-of-six family (and $6k+3$, $n$ even) and the five-layer slice. Even heights use period-$6$ genomes at $m=16,\dots,20$ tiled in $n$ and extended in $m$ by $6$-column strips at a clean cut (no retained--retained adjacency across the strip); odd heights use interface-row genomes at $m=16,17,19,20,21$ ($m=15$ separately) and a strip opposite-ended in every row except the interface row, where exactly two retained edges cross (controlled cut). Tiling is certified by a port automaton (partition of the last row's retained sites, with rim counts; fixed point in at most one step, all six tails accept), the controlled cut by the same automaton with marks on the two interface components (distinct in the base, rim counts summing to at most $1$; one component of rim count $0$ in the strip), so inserting $t$ strips joins components in a path. Its verifier (\texttt{ronda4b/verificar\_todo.py}) ends ``TODO OK''; its simulations are controls, not proof. It does not determine the exact correction for odd $n$ and has had no separate adversarial audit; its value is that a subtle error in the gadget gluing would not be shared by this route.

\section*{AI methodology statement}
This work was produced with substantial assistance from generative AI tools (Muse, Meta's personal AI agent, powered by Muse Spark), directed by the author. The AI tools carried out the literature search, formalised the problem, designed and implemented the exact computation and certificates, and drafted the manuscript text. The author posed the problem class (small, niche, engineering-flavoured theorems), selected which candidates to attack and in which order, and is responsible for the submission. The mathematical claim rests on the accompanying solver-free verification scripts, which any reader can run. In Hexagon's labelling terms the text is primarily AI-generated; the author's human understanding covers the problem statement, formula and engineering reading, not every line of the certificate computation. OpenAI ChatGPT assisted with the English revision, the defect calculation and the figures. Anthropic's Claude carried out a final literature check, drafted the comparison with [7] and repackaged the supplement. The diagrams were generated by simulating the supplied seed patterns.

\end{document}